\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,mathtools,mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage[hyphens]{url}
\usepackage[hidelinks]{hyperref}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}\newcommand{\C}{\mathbb C}
\newcommand{\Sph}{\mathbb S}\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\Perf}{\operatorname{Perf}}\newcommand{\Fun}{\operatorname{Fun}}
\newcommand{\Sw}{\operatorname{Sw}}\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Res}{\operatorname{Res}}\newcommand{\Inf}{\operatorname{Inf}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\GL}{\operatorname{GL}}\newcommand{\im}{\operatorname{im}}
\newcommand{\ev}{\operatorname{ev}}\newcommand{\ch}{\operatorname{ch}}
\newcommand{\dual}{\mathrm{dual}}\newcommand{\unit}{\mathbf1}
\newcommand{\Dcat}{\mathcal D}\newcommand{\Ccat}{\mathcal C}
\newcommand{\PP}{\mathscr P_p}\newcommand{\pp}{\mathsf p}
\newcommand{\wtensor}{\mathbin{\widehat\otimes}}
\newcommand{\CpCochains}{C^*(BC_p;\unit)}
\newcommand{\CpCochainClass}{[\CpCochains]}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\type}{\operatorname{type}}\newcommand{\rk}{\operatorname{rk}}
\newcommand{\qbinom}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_p}
\newcommand{\Rpl}[1]{R_{#1,(p)}}
\newcommand{\TensorOp}{\mathsf T}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\title{Swan induction for the finite-local sphere}
\date{September 27, 2026}
\hypersetup{
 pdftitle={Swan induction for the finite-local sphere},
 pdfauthor={},
 pdfsubject={Rational Swan induction for finite chromatic localizations and applications to algebraic K-theory},
 pdfkeywords={Swan induction, chromatic homotopy theory, equivariant stable
 homotopy theory, finite chromatic localization, algebraic K-theory,
 Morava E-theory, Burnside rings}}
\begin{document}
\begin{abstract}
We establish rational Swan induction for ordinary perfect modules over
the finite-local sphere $L_n^{p,f}\mathbb S$. For a finite abelian
ambient group, subgroups of $p$-rank at most $n+1$ suffice, and this
bound is sharp. The proof combines cyclic homotopy fixed points in
telescopic spectra with the isotropy filtration of a chromatic quotient
of finite genuine spectra. The result proves Conjecture~7.22 of
Clausen--Mathew--Naumann--Noel for Morava $E$-theory and gives a new
proof of their chromatic upper bound for the algebraic $K$-theory of
$L_n^{p,f}\mathbb S$-linear categories. The quotient argument also
produces finite complexes realizing the induction relations. We
formulate the problem of explicit realizations and give two geometric
models at the prime two.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
Swan induction asks which subgroups suffice to generate the
Grothendieck group of representations over a ring spectrum. In
chromatic homotopy theory, the answer depends on height. We prove
an induction theorem for the finite-local sphere, strengthening the
Morava $E$-theory conjecture of Clausen--Mathew--Naumann--Noel
\cite[Conjecture 7.22]{CMNN}.

Fix a prime $p$ and write
\[
 R_n=L_n^{p,f}\Sph,\qquad
 \Rpl n=(R_n)_{(p)}=L_n^f\Sph_{(p)}.
\]
We follow the conventions of \cite{CMNN,LMMT}: the global finite
localization retains $\Sph[1/p]$, so that
$R_0=\Sph[1/p]$ and $\Rpl0=H\Q$.
For an $E_\infty$-ring $R$ and a finite group $G$, let
\[
 \Sw_R(G)=K_0\Fun(BG,\Perf(R))\otimes\Q.
\]
Here $\Perf(R)$ denotes ordinary perfect modules, and the actions are
homotopy-coherent. This is rational Swan theory
\cite{Swan}, \cite[Definition 4.11]{Mal}, and \cite[Definition 6.1]{CMNN}.
A family $\mathcal F$ is an \emph{induction family} if
\begin{equation}\label{eq:induction}
 [R]\in\sum_{H\in\mathcal F}
 \im\bigl(\Ind_H^G:\Sw_R(H)\longrightarrow\Sw_R(G)\bigr).
\end{equation}
The projection formula makes this equivalent to generation of the
whole Swan group. Families are closed under conjugacy and passage
to subgroups.

For $n\geq0$, define
\[
 \begin{split}
 \mathcal F_n^p(G)&=\{H\leq G:H\text{ abelian},\ d(H_p)\leq n+1\},\\
 \mathcal F_n(G)&=\{H\in\mathcal F_n^p(G):H_{p'}\text{ cyclic}\},
 \end{split}
\]
where $H_p$ and $H_{p'}$ are the $p$-primary and prime-to-$p$ factors
of $H$, respectively, and $d(H_p)$ is the minimum number of generators
of $H_p$.

\begin{mainthm}\label{thm:main}
For every $n\geq0$ and every finite abelian group $A$,
$\mathcal F_n^p(A)$ is an induction family for $\Perf(R_n)$, and
$\mathcal F_n(A)$ is an induction family for $\Perf(\Rpl n)$.
The bound $n+1$ on $p$-rank is optimal in both cases.
\end{mainthm}

Induction identities persist under extension of scalars. Together
with CMNN's complex-oriented induction theorem, Theorem~\ref{thm:main}
therefore proves Conjecture~7.22: for a height-$n$ Lubin--Tate theory
$E_n$ with $n\geq1$, the family $\mathcal F_n(G)$ gives Swan induction
for every finite group $G$. The case $p=2$ is
\cite[Theorem E(3)]{CMNN}; the case $n=1$ follows from their
Theorem~7.13, as noted before Conjecture~7.22. The reduction from
arbitrary groups to abelian subgroups uses the complex orientation of
$E_n$; no such reduction is claimed for $R_n$.

CMNN's Swan-induction criterion also gives a new proof of the known
upper bound
\begin{equation}\label{eq:vanishing}
 L_{T(i)}K(\mathcal M)=0\qquad(i>n+1)
\end{equation}
for every small idempotent-complete stable $R_n$-linear category
$\mathcal M$ \cite[Theorem C, Theorems 4.10 and 6.7]{CMNN}; see also
\cite[Theorems 1.1 and B]{LMMT}. This proof avoids $K$-theoretic purity
and the inductive descent--vanishing argument, but retains the
nilpotence inputs: \cite[Lemma 2.3 and Remark 2.4]{LMMT} for the
conservative Morava-$E$ probe, and the theorem on May's nilpotence
conjecture \cite{MNNMay} through CMNN's vanishing criterion.

\subsection{Geometric realizations}
Write $V_r=(C_p)^r$. The quotient argument also produces finite genuine
$V_{n+2}$-cell spectra whose underlying spectra are annihilated by
$L_n^{p,f}$ and whose full geometric fixed points have nonzero Euler
characteristic. Representation suspension gives finite based complexes.
The construction uses exactness on $K_0$, however, and does not specify
their attaching maps. This leads to the following question.

\begin{question}\label{q:explicit}
For every prime $p$ and $n\geq0$, give a uniformly explicit finite
geometric or combinatorial construction of a based $V_{n+2}$-CW
complex $A$ satisfying
\[
 L_n^{p,f}\Sigma^\infty A=0,\qquad
 \widetilde\chi(A^{V_{n+2}})\ne0.
\]
Can such a construction avoid telescopic Swan theory and the
existential lifting of a Grothendieck class?
\end{question}

The question concerns explicit models, not finite existence.
Section~\ref{sec:examples} gives two examples at $p=2$: a coordinate-sign
action on $\mathbb{RP}^2$ for $n=0$, and a four-letter partition-spectrum
construction for $n=1$. The rank $n+2$ is minimal by chromatic Smith
theory and the cyclic Lefschetz formula (Lemma~\ref{lem:eulerrank}).

\subsection{Proof strategy}
Let $e_r\in A(V_r)_{\Q}$ be the Burnside idempotent supported at the
full group, and set $\beta_r=p^r\lambda(e_r)$ in a Swan group.
Proper-subgroup induction is equivalent to $\beta_r=0$. In telescopic
spectra, cyclic homotopy fixed points give
\[
 \Fix_{C_p}(\beta_{r+1})=
 \bigl(p[C^*(BC_p;\unit)]-p^r\bigr)\beta_r.
\]
A decomposition complex supplies $\beta_{2n+2}=0$. The tensor-rank
estimate of Section~\ref{sec:rank} makes the multiplier invertible for
$r>n+1$, so descent gives $\beta_{n+2}=0$. For Morava $E_n$-coefficients,
the cochain class is already the scalar $p^n$, and this estimate is
unnecessary.

Section~\ref{sec:finite} passes to ordinary perfect modules by induction
on height. Quotient finite genuine $G$-spectra by those of underlying
type at least $m+1$. For $G=V_r$, the height-$m$ kernel has a filtration
by tensor ideals, indexed by isotropy rank. Its factor at a rank-$h$
subgroup $H$ is the category of compact
$T(m-h)$-local representations of $G/H$. The full Burnside idempotent
maps to the full idempotent of this quotient group. Since height and
group rank decrease by the same amount, local Swan induction makes
its action zero on every factor. The resulting idempotent action is
nilpotent, hence zero, and induction proves vanishing in the genuine
quotient. The underlying-spectrum functor then gives the ordinary-perfect
relation. A finite $p$-primary tensor factor handles global coefficients.
Finite Euler witnesses follow from exactness on $K_0$; the final two
sections give the applications and explicit models.

\subsection{Conventions}
Categories are stable $\infty$-categories. Intermediate chromatic
categories are $p$-local; $R_n$ and the final
geometric witnesses are integral. A finite $G$-cell spectrum is built
by finitely many attachments of orbit cells $G/H_+\wedge S^a$, not
merely a compact retract. Write $uX$ for its underlying coherent
$G$-spectrum and $\Phi^H X$ for geometric fixed points. Type forgets
the action and is the least $j$ detected by $K(j)$, with $K(0)=H\Q$
and $\type(0)=\infty$. Euler characteristics are reduced. Tensor
products are derived, $\widehat\otimes$ denotes local tensor product,
and $\omega$ denotes compactness. We take small skeleta in forming
Grothendieck groups. Algebraic $K$-theory is nonconnective; its
positive-height localizations agree with the connective version
\cite[Conventions]{CMNN}.

\section{Burnside classes and cyclic fixed points}\label{sec:descent}
For a stable symmetric monoidal category $\Dcat$ with exact tensor
product, write
\[
 \Sw_{\Dcat}(G)=K_0\Fun(BG,\Dcat)_{\Q}.
\]
Permutation objects define a ring homomorphism
\[
 \lambda_{\Dcat}:A(G)_{\Q}\longrightarrow\Sw_{\Dcat}(G),
 \qquad [S]\longmapsto[\unit[S]].
\]
It commutes with induction and restriction. The mark
$\phi^H([S])=|S^H|$ identifies $A(G)_{\Q}$ with a product of copies
of $\Q$: on transitive sets, its matrix is triangular with nonzero
diagonal. For a finite $G$-cell spectrum $X$, cellular additivity gives
\begin{equation}\label{eq:cellular}
 \phi^H(\chi^G(X))=\chi(\Phi^H X),\qquad
 [\unit\otimes uX]=\lambda_{\Dcat}(\chi^G(X)).
\end{equation}
The second identity follows by taking the alternating sum of the finite
orbit-cell filtration; it extends the space-level calculation of
\cite[Example 6.3]{CMNN} to finite cell spectra. It is used over
$p$-local coefficients for $p$-local cell spectra, and over arbitrary
coefficients for integral cell spectra.

\subsection{The induction obstruction}
For $V_r=(C_p)^r$, let $e_r$ have mark one at $V_r$ and zero at all
proper subgroups. Its integral normalization is
\begin{equation}\label{eq:burnside}
 b_r=p^re_r=\sum_{U\leq V_r}w_{r,c}[V_r/U],\qquad
 w_{r,c}=(-1)^cp^{r-c+\binom c2},\quad c=\operatorname{codim}U.
\end{equation}
Indeed, at a subgroup of codimension $t$ the right side has mark
\[
 p^r\sum_{c=0}^t\qbinom tc(-1)^cp^{\binom c2}
 =p^r\prod_{j=0}^{t-1}(1-p^j).
\]
This is $p^r$ for $t=0$ and zero otherwise. The identity follows by
expanding $\prod_{j=0}^{t-1}(1+p^jz)$ and setting $z=-1$.
Put $\beta_r=\lambda_{\Dcat}(b_r)$, with $b_0=\beta_0=1$.
Then
\begin{equation}\label{eq:obstruction}
 \beta_r=0\quad\Longleftrightarrow\quad
 V_r\text{ admits proper-subgroup Swan induction in }\Dcat.
\end{equation}
In fact, $e_r$ restricts to zero on each proper subgroup, so its
linearization annihilates every proper induction by the projection
formula. Conversely, $1-e_r$ is a rational combination of proper
transitive sets. These observations apply to arbitrary inducing
classes, not only permutation classes.

\subsection{Cyclic descent}
Fix $n\geq1$. Let $\Ccat$ be $\Sp_{T(n)}$, $\Sp_{K(n)}$, or the
category of $K(n)$-local $E_n$-modules, and let $\Dcat=\Ccat^\dual$.
In the last case $\Dcat=\Perf(E_n)$
\cite[Example 3.11.3]{FTY}. All operations in $\Ccat$ are localized.

\begin{lemma}\label{lem:norm}
Finite-group homotopy fixed points in $\Ccat$ are exact and preserve
dualizable objects. They commute with colimit-preserving strong
symmetric monoidal functors between these local categories.
\end{lemma}
\begin{proof}
The local norm from homotopy orbits to homotopy fixed points is an
equivalence. The $K(n)$-local result is due to
Greenlees--Sadofsky and Hovey--Sadofsky \cite{GS,HSa}, and the
telescopic result to Kuhn \cite[Theorem 1.5]{Kuhn}; we use
\cite[Theorem 1.1 and Corollary 2.7]{CM}. For local $E_n$-modules,
the underlying norm is the same equivalence.
For $M:BG\to\Dcat$, let $DM$ be its dual diagram. For any $Z\in\Ccat$,
\[
 \underline{\Hom}\bigl(\operatorname*{colim}_{BG}M,Z\bigr)
 \simeq\operatorname*{lim}_{BG}(DM\wtensor Z)
 \simeq\bigl(\operatorname*{colim}_{BG}DM\bigr)\wtensor Z.
\]
Thus the colimit is dualizable, as is the limit. Stability gives
exactness. The stated functors preserve the norm and colimits,
hence also these limits. Naturality retains additional commuting
group actions.
\end{proof}

Let $B=K_0(\Dcat)_{\Q}$. The cochain object
\[
 \CpCochains=\unit^{hC_p}
\]
is the internal dual of $\unit\otimes\Sigma^\infty_+BC_p$.
We write its Grothendieck class as $\CpCochainClass$, and let
$\Fix_H$ denote the additive map on $K_0$ induced by homotopy
$H$-fixed points.

\begin{lemma}[Rank descent]\label{lem:descent}
Taking fixed points in the last factor gives a $B$-linear map
$\Fix_{C_p}:\Sw_{\Dcat}(V_{r+1})\to\Sw_{\Dcat}(V_r)$ satisfying
\begin{equation}\label{eq:descent}
 \Fix_{C_p}(\beta_{r+1})=
 \bigl(p\CpCochainClass-p^r\bigr)\beta_r.
\end{equation}
Consequently,
\begin{equation}\label{eq:integration}
 \Fix_{V_r}(\beta_r)=
 \prod_{j=0}^{r-1}\bigl(p\CpCochainClass-p^j\bigr).
\end{equation}
\end{lemma}
\begin{proof}
Lemma~\ref{lem:norm} defines the map. Tensoring with a dualizable
coefficient object of trivial action commutes with limits, giving
$B$-linearity. Write $V_{r+1}=V_r\oplus C_p$. For a subgroup
$H\leq V_r$ of codimension $d$, the subgroups projecting onto $H$
are $H\oplus C_p$ and the $p^{r-d}$ graphs of maps $H\to C_p$.
Their permutation $C_p$-actions are respectively trivial and free.
The first contributes $\CpCochainClass$; the second contributes one.
In the free case, the homotopy quotient maps to the ordinary quotient
by a $V_r$-equivariant underlying equivalence. The norm comparison
therefore preserves the residual coherent action.
The coefficient of $[\unit[V_r/H]]$ is
\[
 \CpCochainClass\,w_{r+1,d}+p^{r-d}w_{r+1,d+1}
 =\bigl(p\CpCochainClass-p^r\bigr)w_{r,d},
\]
since $w_{r+1,d}=p w_{r,d}$ and $w_{r+1,d+1}=-p^d w_{r,d}$.
Iteration proves \eqref{eq:integration}.
\end{proof}

\subsection{Decomposition spectra}
Decomposition spectra supply the initial local relation. Their
height-one member will also allow passage from $p$-local to global
coefficients in Section~\ref{sec:finite}.

\begin{lemma}\label{lem:decomposition}
For each $k\geq1$ there is an integral finite genuine $V_{2k}$-cell
spectrum $Z_{p,k}$ whose underlying spectrum is $p$-primary of type
$k$ and whose full Euler mark is nonzero. For $k=1$ the full Euler
mark is $-p$.
\end{lemma}
\begin{proof}
Let $\mathcal L_{p^k}$ be the topological poset of proper unordered
orthogonal decompositions of $\C^{p^k}$, and set
\[
 Z_{p,k}=\Sigma^\infty_{V_{2k}}\mathcal L_{p^k}^{\diamond}.
\]
The diamond is unreduced suspension based at a suspension vertex;
no disjoint basepoint is added. By \cite[Proposition 9.1(1),(3)]{ABS},
its underlying spectrum is rationally acyclic, $p$-local, and of
type $k$. We use the decomposition-space statement of ABS, who derive
its chromatic assertion from \cite[Theorem 2.2]{Arone}.

To describe the action, index a basis by $a\in\F_p^k$ and choose a
primitive complex $p$th root $\zeta$. The translations of this basis,
the diagonal operators $e_a\mapsto\zeta^{b\cdot a}e_a$, and the scalar
circle generate the group $\Gamma_k\subset U(p^k)$ of
\cite[Section 2]{AL}. Scalars act trivially on decompositions, so the
action factors through $\Gamma_k/S^1=V_{2k}$. The full fixed
decomposition space is the symplectic building of $\F_p^{2k}$
\cite[Theorem 1.2]{AL} (Theorem~1.1 in the published version).
Solomon--Tits
\cite[Theorem 4.127]{AB} gives its nonzero reduced Euler characteristic,
and hence a nonzero full Euler mark after suspension. When $k=1$
the building consists of $p+1$ points, so that mark is $-p$.

For equivariant finiteness, use the finite cube in the proof of
\cite[Proposition 9.1]{ABS}. Its vertices are spaces of strict chains
of decompositions with prescribed numbers of components. The group
preserves these numbers, and the face maps forget decompositions, so
the cube and its nerve-realization comparison are equivariant. More
explicitly, use iterated equivariant mapping cylinders to form its
total homotopy cofiber. For every subgroup $H\leq V_{2k}$, taking
$H$-fixed points gives the same construction on $H$-fixed chains:
the simplex and cylinder coordinates have trivial action. This is
the nerve construction for the fixed subposet, followed by unreduced
suspension. Thus the comparison with
$\mathcal L_{p^k}^{\diamond}$ is an equivalence on all fixed points.
Each cube vertex is a finite union of compact smooth unitary
homogeneous manifolds, hence has a finite equivariant triangulation
\cite{Illman}. Cellular approximation and mapping cylinders now give
a finite $V_{2k}$-cell model. Rational acyclicity and $p$-locality imply
that its underlying spectrum is $p$-primary.
\end{proof}

\begin{corollary}\label{lem:seed}
In each coefficient category above, $\beta_{2n+2}=0$.
\end{corollary}
\begin{proof}
Take $k=n+1$ in Lemma~\ref{lem:decomposition}, and write
$a=\chi^{V_{2k}}(Z_{p,k})$ and $c=\phi^{V_{2k}}(a)\ne0$.
The underlying type implies $\lambda(a)=[\unit\otimes uZ_{p,k}]=0$.
Marks give $e_{2k}a=ce_{2k}$, so $c\beta_{2k}=0$.
Cancel $c$ rationally.
\end{proof}

\section{A rank estimate for tensor categories}\label{sec:rank}
The following estimate will make the descent multipliers invertible.
Its hypothesis is a splitting of an object after a conservative tensor
functor, not merely an equality of numerical ranks.

\begin{proposition}\label{prop:rank}
Let $F:\Dcat\to\mathcal E$ be a conservative exact strong symmetric
monoidal $\Sph_p^\wedge$-linear functor between small idempotent-complete
stable symmetric monoidal categories with exact tensor products.
Suppose $F(Y)\simeq\unit_{\mathcal E}^{\oplus D}$, where $D\geq1$,
and $[Y]\in K_0(\Dcat)_{\Q}$ is algebraic over $\Q$. Then $[Y]-c$
is a unit for every $c\in\Q\setminus\{-D,-D+1,\ldots,D\}$.
\end{proposition}

Write $B=K_0(\Dcat)_{\Q}$ and
\[
 \Lambda^{(p')}=\Q[\pp_m:p\nmid m],\qquad
 \sigma_D:\Lambda^{(p')}\longrightarrow
 \Q[z_1,\ldots,z_D]^{\Sigma_D},\quad
 \pp_m\longmapsto\sum_i z_i^m.
\]
The rank identities realize prime-to-$p$ Adams values as traces in
dimension at most $D$. Algebraicity makes these traces finite-valued,
so connected monodromy can be removed without changing them.
Symmetric-group projectors in chromatic rank arguments go back to
Jeff Smith \cite[Appendix C]{Ravenel}; see also \cite[Section 6]{KL}.
We verify the operations needed here directly; general polynomial
functoriality of stable $K_0$ is established in
\cite[Proposition 3.7]{BGMN}.

\subsection{Projective tensor operations}
Using split Grothendieck groups for ordinary projective modules,
Brauer's projective-character theory gives an isomorphism of induction
algebras
\begin{equation}\label{eq:projectives}
 \PP=\bigoplus_{d\geq0}
 K_0(\operatorname{proj}\Z_p[\Sigma_d])_{\Q}
 \simeq\Lambda^{(p')}.
\end{equation}
Every field is a splitting field for $\Sigma_d$
\cite[Theorem 11.5]{James}, and projectives lift over $\Z_p$.
The ordinary characters of indecomposable projectives are independent
and span the class functions supported on $p$-regular classes
\cite[Part III, Chapters 14--16]{Serre}; the integral lattice statement
is also recalled in \cite[Section 1]{LW}.
The Frobenius characteristic
\[
 \ch(\chi)=\sum_{\mu\vdash d}\frac{\chi(\mu)}{z_\mu}\pp_\mu,
 \qquad z_\mu=\prod_j j^{m_j}m_j!,
\]
where $m_j$ is the multiplicity of $j$ in $\mu$, identifies these
characters with the span of partitions all of whose parts are prime
to $p$. The induction formula proves \eqref{eq:projectives}.
In particular, $\pp_m$ is the rational virtual projective character
that takes value $m$ on $m$-cycles and zero elsewhere.

A finite projective right $\Z_p[\Sigma_d]$-module $P$ lifts to a finite
projective $\Sph_p^\wedge[\Sigma_d]$-module $\widetilde P$
\cite[Corollary 7.2.2.19 and Remark 7.2.2.20]{HA}.
For an actual object $X$, define its projective tensor construction by
\[
 \TensorOp_P(X)=
 \widetilde P\otimes_{\Sph_p^\wedge[\Sigma_d]}X^{\otimes d}.
\]
The relative tensor can be computed in $\Ind(\Dcat)$; projectivity
makes the result a retract of a finite sum of tensor powers, so it
belongs to $\Dcat$. Additivity in $P$ and induction give an algebra
map $\ev_X:\PP\to B$.

\begin{lemma}\label{lem:operations}
For $p\nmid m$, the rule $[X]\mapsto\ev_X(\pp_m)$ defines a unital
$\Q$-algebra endomorphism $\psi^m$ of $B$, and $\psi^1=\mathrm{id}$.
\end{lemma}
\begin{proof}
For a cofiber sequence $X'\to X\to X''$, the tensor-cube filtration
of $X^{\otimes m}$ has graded terms
\[
 \Ind_{\Sigma_i\times\Sigma_{m-i}}^{\Sigma_m}
 \bigl((X'')^{\otimes i}\otimes(X')^{\otimes(m-i)}\bigr),
 \qquad 0\leq i\leq m.
\]
The tensor powers carry the symmetry actions of the stable tensor
category, including the Koszul signs under graded realizations.
The full-cycle character restricts to zero on every proper two-block
Young subgroup. Injectivity of projective characters makes each
mixed term vanish after virtual projective evaluation. This proves
additivity on cofiber sequences, including suspension.

For multiplicativity, use
\[
 \Ind_{\operatorname{diag}\Sigma_m}^{\Sigma_m\times\Sigma_m}\pp_m
 =\pp_m\boxtimes\pp_m.
\]
Both characters are $m^2$ on a pair of $m$-cycles and zero elsewhere.
Evaluating on $X^{\otimes m}\otimes Z^{\otimes m}$ gives the assertion.
For an actual projective $P$, its coinvariant sphere module is finite
projective, with $\pi_0$ equal to the ordinary $\Z_p$-coinvariants.
These are free, of rank the multiplicity of the trivial ordinary
character. The resulting object is a sum of that many units, by the
projective-module comparison in \cite[Corollary 7.2.2.19]{HA}.
For $\pp_m$ this multiplicity is one. This proves unitality, and
$\pp_1$ acts as the identity.
\end{proof}

\subsection{The specialization kernel}
\begin{lemma}\label{lem:kernel}
If $F(Y)\simeq\unit_{\mathcal E}^{\oplus D}$, then
$\ker\sigma_D\subseteq\ker\ev_Y$.
\end{lemma}
\begin{proof}
Fix a degree $d$. A partition is $p$-regular if no part occurs
$p$ or more times. For each $p$-regular partition $\mu\vdash d$, let
$P_\mu$ be the indecomposable projective $\Z_p[\Sigma_d]$-module
lifting the projective cover of the simple module indexed by $\mu$.
James's unitriangularity theorem \cite[Chapters 11--12]{James} and
Brauer reciprocity \cite[Part III, Chapters 14--16]{Serre} give
\[
 \ch(P_\mu)=s_\mu+\sum_{\lambda\lhd\mu}d_{\lambda\mu}s_\lambda,
 \qquad d_{\lambda\mu}\in\Z_{\geq0},
\]
where $s_\lambda$ is a Schur function and $\lambda\lhd\mu$ means that
$\mu$ strictly dominates $\lambda$.

Write $\ell(\mu)$ for the number of rows of $\mu$.
Dominance implies $\ell(\lambda)\geq\ell(\mu)$ in this sum.
Since $s_\lambda(z_1,\ldots,z_D)=0$ exactly when $\ell(\lambda)>D$,
the specialization of $\ch(P_\mu)$ is zero for $\ell(\mu)>D$.
For $\ell(\mu)\leq D$, the surviving expressions are still unitriangular
in the Schur basis and hence linearly independent. Consequently
\[
 (\ker\sigma_D)_d=
 \operatorname{span}_{\Q}\{\ch(P_\mu):\mu\text{ is }p\text{-regular},\ \ell(\mu)>D\}.
\]

For each projective on the right, the module
\begin{equation}\label{eq:integraltensor}
 P_\mu\otimes_{\Z_p[\Sigma_d]}(\Z_p^D)^{\otimes d}
\end{equation}
is $\Z_p$-free, and its generic fiber, viewed as a polynomial
representation of $\GL_D$, has character
$\sigma_D(\ch(P_\mu))=0$, by the usual Frobenius character formula.
It is therefore zero. The corresponding finite projective sphere module
$\TensorOp_{P_\mu}((\Sph_p^\wedge)^{\oplus D})$ has zero $\pi_0$, so
is zero \cite[Corollary 7.2.2.19]{HA}. Extending to $\mathcal E$ and
using the specified splitting of $F(Y)$ gives
$F(\TensorOp_{P_\mu}(Y))=0$. Conservativity gives
$\TensorOp_{P_\mu}(Y)=0$, and the displayed spanning formula proves
the lemma.
\end{proof}

Only the additive operations $\psi^m$ act on virtual classes.
The map $\ev_Y$ is evaluated on the fixed object $Y$, and
conservativity is applied to actual zero objects.

\subsection{Finite-valued power sums}
\begin{lemma}\label{lem:moments}
Let $k$ be an algebraically closed field of characteristic zero.
Suppose that $(a_m)_{m\geq1,\,p\nmid m}$ takes finitely many values in
$k$ and that evaluation $\pp_m\mapsto a_m$ annihilates $\ker\sigma_D$.
There are a vector space $W$ with $\dim W\leq D$ and a finite-order
automorphism $h$ of $W$ such that
\[
 a_m=\operatorname{tr}(h^m\mid W)\qquad(p\nmid m).
\]
In particular, if $a_1\in\Q$, then $a_1\in\Z$ and $|a_1|\leq D$.
\end{lemma}
\begin{proof}
Choose a primitive $p$th root $\zeta\in k$ and form the formal series
\[
 H(t)=\exp\left(\sum_{p\nmid m}(\zeta^m-1)a_m\frac{t^m}{m}\right)
       \in 1+tk[[t]].
\]
We first construct a nonzero polynomial $P$, of degree at most $D$, with
\begin{equation}\label{eq:twisted}
 P(t)=H(t)P(\zeta t).
\end{equation}
For universal power sums, $P(t)=\prod_i(1-z_it)$ is a solution.
Thus every $(D+1)$-minor of the coefficient matrix of
$P\mapsto P-HP(\zeta t)$ vanishes universally. Each minor is a
polynomial in finitely many power sums; the specialization hypothesis,
after extension of scalars to $k$, makes it vanish here as well.
There are only $D+1$ columns, so their independence would be detected
by finitely many rows. The specialized system therefore has a nonzero
solution. If its order at zero is $j$, equation~\eqref{eq:twisted}
forces $\zeta^j=1$. Dividing by $t^j$ preserves the equation, after
which we normalize $P(0)=1$.

Choose a semisimple $g\in\GL(V)$ with
$\det(1-tg)=P(t)$ and $\dim V=\deg P\leq D$, allowing $V=0$ when $P=1$.
Formal logarithms of \eqref{eq:twisted} give
$a_m=\operatorname{tr}(g^m\mid V)$ for $p\nmid m$.
Let $\mathcal G=\overline{\langle g\rangle}^{\mathrm{Zar}}$
and $T=\mathcal G^\circ$. The group $\mathcal G$ is diagonalizable,
$T$ is a torus, and $\mathcal G/T$ is finite
\cite[Remark 12.5, Theorem 12.9(c), and Section 12e]{Milne}.
Choose $N$ divisible by $p$ and by $|\mathcal G/T|$.
The $N$th-power map has image $T$, so the integer powers of $g^N$
are dense in $T$. The same holds for nonnegative powers. Indeed, if
$u=g^N$ and $Z_+$ is their closure, the descending chain
$Z_+\supseteq uZ_+\supseteq u^2Z_+\supseteq\cdots$ stabilizes by
Noetherianity. Translating back gives $uZ_+=Z_+$, so $Z_+$ contains
all integer powers of $u$.

For $p\nmid m$, the regular function
$t\mapsto\operatorname{tr}(g^m t\mid V)$ on $T$ takes only the finitely
many values $a_{m+Na}$ on this dense set. It is therefore constant,
since $T$ is irreducible. As $g$ commutes with $T$, the $T$-weight
decomposition identifies its constant coefficient with
$\operatorname{tr}(g^m\mid V^T)$. Set $W=V^T$ and $h=g|_W$.
Evaluation at $t=1$ gives the required trace identity, and $h^N=1$
because $g^N\in T$.
Finally, $a_1$ is a sum of at most $D$ roots of unity. If it is rational,
it is an integer; embedding their cyclotomic field into $\C$ gives
$|a_1|\leq D$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:rank}]
If $[Y]-c$ were not a unit, a maximal ideal would give a homomorphism
$\chi:B\to k$ to an algebraically closed field with $\chi([Y])=c$.
Choose a nonzero $f\in\Q[t]$ with $f([Y])=0$.
By Lemma~\ref{lem:operations}, each
$a_m=\chi(\psi^m([Y]))$ is a root of $f$, so these values form a finite
set. Lemma~\ref{lem:kernel} gives the rank-$D$ power-sum identities.
Lemma~\ref{lem:moments} now implies
$c=a_1\in\{-D,-D+1,\ldots,D\}$, a contradiction.
\end{proof}

\section{The telescopic Euler relation}\label{sec:local}
Let $\Dcat_n=(\Sp_{T(n)})^\dual$, and let $\lambda_n$ be its
permutation linearization.

\begin{proposition}\label{prop:local}
For every $n\geq1$, one has
\[
 \lambda_n(e_{n+2})=0
 \quad\text{in }\Sw_{\Dcat_n}(V_{n+2}).
\]
\end{proposition}
\begin{proof}
Localized scalar extension gives an exact strong symmetric monoidal
functor
\begin{equation}\label{eq:probe}
 F:\Dcat_n\longrightarrow\Perf(E_n),\qquad
 X\longmapsto L_{K(n)}(E_n\otimes X).
\end{equation}
The target is ordinary perfect by \cite[Example 3.11.3]{FTY}.
This functor is conservative. If $F(X)=0$, base change to a residue
Morava $K$-theory gives $K(n)_*X=0$. The internal endomorphism
algebra $X\wtensor DX$ is then a $T(n)$-local, $K(n)$-acyclic unital
ring spectrum; its ordinary ring structure is supplied by the lax
monoidal forgetful functor. By \cite[Lemma 2.3 and Remark 2.4]{LMMT}, it is
$T(n)$-acyclic, hence zero. In particular $\mathrm{id}_X=0$.
The local categories are $p$-complete, since $p$-inverted spectra
are acyclic \cite[Lemma 2.2(v)--(vi)]{LMMT}; their unit maps give
the required $\Sph_p^\wedge$-linear structures.

The cyclic-cochain calculation \cite[Lemma 4.2]{CMNN} is
\begin{equation}\label{eq:Erank}
 C^*(BC_p;E_n)\simeq E_n^{\oplus p^n}.
\end{equation}
Set $Y=\CpCochains$. Lemma~\ref{lem:norm} gives
$F(Y)\simeq E_n^{\oplus p^n}$. Applying \eqref{eq:integration} to
$\beta_{2n+2}=0$ from Corollary~\ref{lem:seed}, and dividing by
$p^{2n+2}$, gives
\[
 \prod_{j=-1}^{2n}\bigl(\CpCochainClass-p^j\bigr)=0.
\]
Thus $[Y]$ is algebraic. Proposition~\ref{prop:rank}, applied with
$D=p^n$, makes the factors at $p^{-1}$ and at
$p^{n+1},\ldots,p^{2n}$ units. Canceling these factors gives the cochain relation
\begin{equation}\label{eq:cochain-polynomial}
 \prod_{j=0}^{n}\bigl(\CpCochainClass-p^j\bigr)=0
 \quad\text{in }K_0(\Dcat_n)_{\Q}.
\end{equation}
In particular, $p\CpCochainClass-p^r$ is a unit for $r>n+1$.
Starting again from $\beta_{2n+2}=0$, successive applications of
\eqref{eq:descent} give $\beta_{n+2}=0$. Division by $p^{n+2}$
proves the proposition.
\end{proof}

\begin{remark}\label{rem:Eshortcut}
For $\Perf(E_n)$, equation~\eqref{eq:Erank} makes the multiplier in
\eqref{eq:descent} equal to $p^{n+1}-p^r$.
Thus Corollary~\ref{lem:seed} and cyclic descent alone prove
$\lambda_{\Perf(E_n)}(e_{n+2})=0$, without the tensor-rank estimate.
The extra argument above is needed for the finite-local sphere.
\end{remark}

\begin{example}[An annihilating representation at height two]\label{ex:heighttwo}
At $p=2$, the height-two cochain relation can be derived from a single
projective representation of $\Sigma_6$. This gives a direct calculation
using Lemma~\ref{lem:operations} and the geometric seed, without the
specialization or finite-monodromy lemmas.
Work in $\Dcat_2$ and let $F$ be the conservative functor
\eqref{eq:probe}.

\smallskip
\emph{A rank-two cofiber.}
Constant cochains and the universal double-cover transfer define maps
$\eta,\tau:\unit\to C^*(BC_2;\unit)$. The second map is adjoint to the
stable transfer $\Sigma^\infty_+BC_2\to\Sigma^\infty_+EC_2\simeq\Sph$,
after extension to the local unit. Set
\begin{equation}\label{eq:transfer-reduced}
 C_{\mathrm{tr}}=
 \operatorname{cofib}\bigl(\unit^{\oplus2}
       \xrightarrow{(\eta,\tau)}C^*(BC_2;\unit)\bigr).
\end{equation}
For the Honda height-two theory, choose a periodic coordinate $t$
whose reduction is the standard Honda $2$-typical coordinate, so
$[2](t)\equiv t^4\pmod{\mathfrak m}$, where
$\mathfrak m=(2,u_1)\subset E_2^0=W(\F_4)[[u_1]]$.
The cyclic-cohomology calculation and Quillen's transfer formula
\cite{Quillen} give
\[
 E_2^0(BC_2)=E_2^0[[t]]/([2](t)),\qquad
 \tau\longmapsto [2](t)/t;
\]
see \cite[Lemma 4.2]{CMNN} and \cite[Section 2, equation (1)]{BPtransfer}.
Modulo $\mathfrak m$, the two columns of $F(\eta,\tau)$ are $1$ and $t^3$
in $\F_4[t]/(t^4)$. They extend to a basis, so
\[
 F(C_{\mathrm{tr}})\simeq E_2^{\oplus2},\qquad
 [C_{\mathrm{tr}}]=[C^*(BC_2;\unit)]-2.
\]
Only the cofiber is used; no splitting into two units is asserted in
$\Dcat_2$.

\smallskip
\emph{The annihilator.}
Use the tableau and its row and column groups
\[
 \begin{array}{ccc}1&2&3\\4&5&\\6&&\end{array},\qquad
 \mathsf R=\Sigma_{\{1,2,3\}}\times\Sigma_{\{4,5\}},\qquad
 \mathsf C=\Sigma_{\{1,4,6\}}\times\Sigma_{\{2,5\}}.
\]
The hook lengths are $5,3,1,3,1,1$, with product $45$. Thus
\begin{equation}\label{eq:young321}
 e_{321}=\frac1{45}
   \left(\sum_{r\in\mathsf R}r\right)
   \left(\sum_{c\in\mathsf C}\operatorname{sgn}(c)c\right)
       \in\Z_2[\Sigma_6]
\end{equation}
is a Young idempotent
\cite[Proposition 6.4 with $d=3$, and Section 6.5, equation (6.5)]{KL}.
Its right ideal $P_{321}=e_{321}\Z_2[\Sigma_6]$ is projective and,
by the hook-length formula, has $\Z_2$-rank $6!/45=16$.
This rank can also be read directly from the idempotent: its identity
coefficient is $1/45$, so its trace on the regular representation is
$6!/45$.
The first column alternates three tensor positions. It annihilates
$(E_2^{\oplus2})^{\otimes6}$: in each basis tensor, two of those
three entries agree, and terms cancel in pairs. Consequently the
projective tensor construction satisfies
\begin{equation}\label{eq:young321-zero}
 F(\TensorOp_{P_{321}}(C_{\mathrm{tr}}))=0,
 \qquad \TensorOp_{P_{321}}(C_{\mathrm{tr}})=0,
\end{equation}
where the second equality uses conservativity. This is an actual zero
object, not a numerical rank calculation.

The ordinary character of $P_{321}$ is zero on classes with an even
cycle and has the following remaining values:
\[
\begin{array}{c|rrrr}
 \text{cycle type}&1^6&3\,1^3&3^2&5\,1\\ \hline
 \chi_{P_{321}}&16&-2&-2&1\\
 z_\mu&720&18&18&5
\end{array}
\]
They may be checked directly from \eqref{eq:young321} by computing
$\operatorname{tr}(L_{e_{321}}R_g\mid\Q_2[\Sigma_6])$.
Injectivity of projective characters also gives the identity
\[
 4[P_{321}]=[\Z_2[C_5\backslash\Sigma_6]]
             -[\Z_2[(C_3\times C_3)\backslash\Sigma_6]],
\]
where $C_5=\langle(12345)\rangle$ and
$C_3\times C_3=\langle(123),(456)\rangle$.
The two permutation characters have values $(144,0,0,4)$ and
$(80,8,8,0)$ on the four listed classes. Their modules are projective
because the subgroup orders are odd. Thus the Frobenius characteristic is
\[
 \ch(P_{321})=
 \frac{\pp_1^6-5\pp_1^3\pp_3-5\pp_3^2+9\pp_1\pp_5}{45}.
\]
Evaluating \eqref{eq:young321-zero} gives the explicit identity
\begin{equation}\label{eq:young321-relation}
 [C_{\mathrm{tr}}]^6
 -5[C_{\mathrm{tr}}]^3\psi^3([C_{\mathrm{tr}}])
 -5\psi^3([C_{\mathrm{tr}}])^2
 +9[C_{\mathrm{tr}}]\psi^5([C_{\mathrm{tr}}])=0.
\end{equation}
Here $\psi^3,\psi^5$ are the Grothendieck-ring operations of
Lemma~\ref{lem:operations}.

\smallskip
\emph{Eliminating the extraneous factors.}
Independently, the seed $\beta_6=0$ and \eqref{eq:integration} give
\begin{equation}\label{eq:heighttwo-coarse}
 f([C_{\mathrm{tr}}])=0,\qquad
 f(T)=(T+\tfrac32)(T+1)T(T-2)(T-6)(T-14).
\end{equation}
Under a residue-field character, let $a,b,c$ be the values of
$[C_{\mathrm{tr}}]$ and its third and fifth Adams operations. All three lie in $\{-\tfrac32,-1,0,2,6,14\}$, since the operations are unital
$\Q$-algebra endomorphisms. Equation~\eqref{eq:young321-relation} becomes
\[
 a^6-5a^3b-5b^2+9ac=0.
\]
If $a=-\tfrac32$, the first term has denominator $64$ in lowest terms,
whereas the other terms have denominators dividing $16$, a contradiction.
If $a=6$ or $14$, then $|b|,|c|\leq14$ would imply
\[
 a^6\leq70a^3+980+126a,
\]
which fails at both values. Thus
$[C_{\mathrm{tr}}]+\tfrac32$, $[C_{\mathrm{tr}}]-6$, and
$[C_{\mathrm{tr}}]-14$ belong to no maximal ideal and are units.
Canceling them in \eqref{eq:heighttwo-coarse} yields
$[C_{\mathrm{tr}}]([C_{\mathrm{tr}}]+1)([C_{\mathrm{tr}}]-2)=0$, or
\begin{equation}\label{eq:heighttwo-cubic}
 \bigl([C^*(BC_2;\unit)]-1\bigr)
 \bigl([C^*(BC_2;\unit)]-2\bigr)
 \bigl([C^*(BC_2;\unit)]-4\bigr)=0.
\end{equation}
This proof has not assumed that the Adams operations fix the cochain
class or that the Grothendieck ring is reduced. By Lemma~\ref{lem:norm}
and the projection formula, tensor powers of cochains are cochains on
products. Expanding \eqref{eq:heighttwo-cubic} therefore gives
\begin{equation}\label{eq:heighttwo-two}
 [C^*(B(C_2)^3;\unit)]+14[C^*(BC_2;\unit)]
   =7[C^*(B(C_2)^2;\unit)]+8[\unit].
\end{equation}
The same calculation works in dualizable $K(2)$-local spectra.
\end{example}

\begin{remark}\label{rem:heighttwo-nonsplitting}
In $K(2)$-local spectra at $p=2$, the cochain object is not a direct
sum of four units. Here $\unit=L_{K(2)}\Sph$. Choose $E_2$ for the
Honda formal group $\mathbb H_2$ over $\F_4$, with
$E_2^0=W(\F_4)[[u_1]]$ and $\mathfrak m=(2,u_1)$. The cyclic
cohomology calculation gives
\[
 E_2^0(BC_2)/\mathfrak m\cong\F_4[t]/(t^4).
\]
The unextended Morava stabilizer
$\mathbb S_2=\operatorname{Aut}_{\F_4}(\mathbb H_2)$ contains an
order-three automorphism given by $t\mapsto\zeta t$ in the Honda
coordinate, where $\zeta\in\F_4$ is a primitive cube root
\cite[Section 1.1]{Beaudry}. Choosing a generator or
its inverse to match the action convention, its action on the displayed
cohomology has eigenvalues $1,\zeta,\zeta^2,1$. The comparison
$L_{K(2)}(E_2\otimes C^*(BC_2;\unit))\simeq C^*(BC_2;E_2)$ is natural
in coefficient automorphisms. A splitting into four units would
therefore make this representation trivial: $\mathbb S_2$ fixes the
residue field of $E_2^0$, and each unit summand supplies an invariant
basis vector. This contradicts the displayed eigenvalues.
This distinguishes objects only; it does not imply that their classes
differ in rational $K_0$ or that all three roots in
\eqref{eq:heighttwo-cubic} occur.
\end{remark}

\section{Chromatic quotients and Euler realization}\label{sec:finite}
We pass from the local relation to the finite-local sphere by induction
on height in a quotient of genuine spectra. The height layers have a
second filtration, by isotropy; its factors are compact telescopic
representations of smaller quotient groups.

\subsection{The quotient and its layers}
For a finite group $G$, put
\[
 \mathcal S(G)=(\Sp^G_{(p)})^\omega,\qquad
 \mathcal I_a(G)=\{X\in\mathcal S(G):\type(uX)\geq a\},
 \qquad \mathcal I_0(G)=\mathcal S(G).
\]
Each $\mathcal I_a(G)$ is a thick tensor ideal of $\mathcal S(G)$:
smashing with a finite spectrum cannot decrease the underlying type.
Write
\begin{equation}\label{eq:chromaticquotient}
 \mathcal Q_m(G)=\bigl(\mathcal S(G)/\mathcal I_{m+1}(G)\bigr)^{\mathrm{idem}},
 \qquad \mathcal Q_{-1}(G)=0.
\end{equation}
This is the compact symmetric monoidal category of the smashing finite
localization $\mathcal L_{m,G}$ away from $\mathcal I_{m+1}(G)$.
The kernel of $\mathcal Q_m(G)\to\mathcal Q_{m-1}(G)$ is the thick
tensor ideal
\[
 \mathcal J_m(G)=\bigl(\mathcal I_m(G)/\mathcal I_{m+1}(G)\bigr)^{\mathrm{idem}}.
\]
Compact localization and cofinality give exactness at the middle term of
\begin{equation}\label{eq:heightKzero}
 K_0(\mathcal J_m(G))_{\Q}\longrightarrow K_0(\mathcal Q_m(G))_{\Q}
 \longrightarrow K_0(\mathcal Q_{m-1}(G))_{\Q};
\end{equation}
see \cite[Theorem 2.1 and Lemma 0.6]{Neeman}. Here the triangle
relations give
$K_0(\mathcal A/\mathcal B)=K_0(\mathcal A)/\im K_0(\mathcal B)$
for a Verdier quotient, and passage to the idempotent completion is
injective on $K_0$ by cofinality. These facts give the asserted middle
exactness without assuming surjectivity onto the completed quotient.
All these categories carry the action of finite genuine permutation
spectra.
Let $\rho_{m,G}:A(G)_{\Q}\to K_0(\mathcal Q_m(G))_{\Q}$ be permutation
linearization. This is a map of Grothendieck rings. Throughout the argument,
vanishing of a Burnside class refers to this map, not to its action
as an endomorphism of the localized sphere.

We use $T(0)=H\Q$, and set $\Sp_{L_s^f}=0$ for $s<0$.
For elementary abelian $G$, rank gives a convenient isotropy filtration.

\begin{lemma}[The isotropy factors of a height layer]\label{lem:heightstrata}
Let $G=V_r$. The category $\mathcal J_m(G)$ has a finite filtration by
thick tensor ideals of $\mathcal Q_m(G)$, with idempotent-completed
successive quotients
\begin{equation}\label{eq:heightstrata}
 \prod_{\substack{H\leq G\\\rk(H)=h}}
       \Fun\bigl(B(G/H),\Sp_{T(m-h)}\bigr)^\omega,
 \qquad 0\leq h\leq\min(m,r).
\end{equation}
The action of a finite $G$-set $S$ on the $H$-factor is tensoring with
the local permutation object $\unit[S^H]$, with its $G/H$-action.
\end{lemma}
\begin{proof}
Put $A_m=\mathcal L_{m,G}\Sph_G$. We first identify its geometric fixed
points. Chromatic Smith theory and type-function realization give
\begin{equation}\label{eq:minimumtype}
 \min_{X\in\mathcal I_a(G)}\type(\Phi^H X)
      =\max\{a-\rk(H),0\};
\end{equation}
The lower bound follows by applying \cite[Theorem 2.1]{BHNNNS} to
$\Res_H^G X$. For realization, put $f_a(H)=\max\{a-\rk(H),0\}$.
If $K\leq H$, then
\[
 f_a(K)\leq f_a(H)+\rk(H/K),
\]
since $\rk(H/K)=\rk(H)-\rk(K)$. Thus $f_a$ satisfies the inequalities
of \cite[Theorem 1.3]{BHNNNS}, which realizes it.
Applying $\Phi^H$ to the local unit gives the finite localization
associated to the thick tensor ideal generated by
$\Phi^H\mathcal I_{m+1}(G)$. To verify this, its unit fiber lies in the
localizing subcategory generated by those images, while its tensor
product with each image and its dual vanishes. The latter condition
is locality. The thick-subcategory theorem
\cite[Theorem 7]{HopkinsSmith} and \eqref{eq:minimumtype} therefore give
\begin{equation}\label{eq:geometricunit}
 \Phi^H A_m\simeq L_{m-h}^f\Sph_{(p)},\qquad h=\rk(H).
\end{equation}
Equation~\eqref{eq:geometricunit} is an equivalence of ordinary spectra.
It lifts to coherent $G/H$-spectra with trivial action, since the unit
map factors through pointwise finite localization; it is not an
identification of genuine residual spectra.

In the presentable localized category, let $\mathcal T_m$ be the kernel
of localization to height $m-1$. Its colocalization is tensoring with
$\operatorname{fib}(A_m\to A_{m-1})$, where $A_{-1}=0$. Isotropy localization
and colocalization are also tensor functors \cite[Theorem 8.6]{BHV}, so they
commute with this colocalization and with the height localizations.
Consequently, taking an isotropy quotient of $\mathcal T_m$ gives the
height kernel in the corresponding isotropy quotient.

Let $\mathcal F_h^{\mathrm{iso}}$ be the family of subgroups of rank
at most $h$, and let $\mathcal T_{m,\leq h}$ be the intersection of
$\mathcal T_m$ with $\mathcal F_h^{\mathrm{iso}}$-isotropy objects.
These are localizing tensor ideals of the ambient localized category:
both the height-kernel condition and
$(E\mathcal F_h^{\mathrm{iso}})_+\otimes Z\simeq Z$ are preserved by
tensoring with any object. Each intersection is generated by the
ambient compact objects
\[
 \mathcal L_{m,G}(X\otimes G/K_+),\qquad
 X\in\mathcal I_m(G),\quad K\in\mathcal F_h^{\mathrm{iso}}.
\]
Indeed, applying $(E\mathcal F_h^{\mathrm{iso}})_+\otimes-$ to the
compact generators of $\mathcal T_m$ generates this intersection,
and its cellular filtration gives the displayed generators. Thus the
inclusions preserve compact objects, and
$\mathcal J_{m,\leq h}=\mathcal T_{m,\leq h}\cap\mathcal Q_m(G)$
gives the claimed filtration by thick tensor ideals. The usual
isotropy quotient at $H$
is the category of coherent $G/H$-spectra, with geometric fixed points
as quotient functor \cite[Theorem 5.1.27]{AMGR}. In the quotient at a
subgroup $H$ of rank $h$, a displayed generator indexed by $K$ of rank
at most $h$ vanishes unless $K=H$. For $K=H$, its image is the free
$G/H$-object on the underlying spectrum of $\Phi^H X$, after finite
localization.

By \eqref{eq:geometricunit}, the ambient coefficient ring at $H$ is
$\Rpl{s}$, where $s=m-h\geq0$, and the height colocalization becomes
tensoring with $\operatorname{fib}(\Rpl{s}\to\Rpl{s-1})$.
Here $\Rpl{-1}=0$. The resulting factor is therefore the category of
$\Rpl{s-1}$-acyclic $\Rpl{s}$-modules with $G/H$-action.
Equation~\eqref{eq:minimumtype} with $a=m$, together with the
thick-subcategory theorem, shows that the underlying spectra
$\Phi^H X$ for $X\in\mathcal I_m(G)$ generate precisely the thick
subcategory of finite spectra of type at least $s$.
Hence the factor is generated by the free $G/H$-object on
$\Rpl{s}\otimes F_s$, for a finite type-$s$ spectrum $F_s$.
Torsion--completion duality identifies this category with
$\Fun(B(G/H),\Sp_{T(s)})$
\cite[Theorem 2.21(3) and Proposition 2.34]{BHV}; for $s=0$ this is
just rational spectra. The completion is $T(s)$-localization, since
among $L_s^f$-local spectra the $F_s$-acyclic and $T(s)$-acyclic objects
are exactly the $L_{s-1}^f$-local objects.
There is no factor for $h>m$, by \eqref{eq:geometricunit}.
Taking compact objects gives \eqref{eq:heightstrata}, with idempotent
completion as in \cite[Theorem 2.1]{Neeman}. Distinct subgroups of the
same rank are incomparable, which gives the displayed finite product.
Finally, $\Phi^H(\Sigma_G^\infty S_+)=\Sigma^\infty(S^H)_+$, and
completion commutes with tensoring by this finite permutation object.
This proves the assertion about the action.
\end{proof}

The product in \eqref{eq:heightstrata} describes a successive quotient,
not a splitting of $\mathcal J_m(G)$. The stages are ideals in the
ambient tensor category; they need not contain its unit. Their images
in $K_0(\mathcal Q_m(G))_{\Q}$ are therefore ideals and are preserved
by the Burnside action. No injectivity of the maps from the stages'
Grothendieck groups is needed. Compactness follows from the generators
above, not from compactness of arbitrary isotropy pieces.

\subsection{Idempotents and induction on height}
We use a simple consequence of exactness on $K_0$. If an idempotent
operator $e$ preserves a finite filtration of a stable category and
acts as zero on the rational $K_0$ of each completed quotient, then it
acts as zero on the rational $K_0$ of the whole category. Indeed,
exactness makes $e$ lower the induced filtration on $K_0$; hence some
power $e^N$ is zero. Since $e^N=e$, the assertion follows. Only
exactness at the middle term is needed, not surjectivity onto the
$K_0$ of an idempotent-completed quotient.

\begin{proposition}\label{prop:quotientvanishing}
For $m\geq0$ and $r\geq m+2$, the full-group idempotent satisfies
\[
 \rho_{m,V_r}(e_r)=0.
\]
\end{proposition}
\begin{proof}
Fix $G=V_r$ and induct on $m$, starting with $\mathcal Q_{-1}(G)=0$.
On the $H$-factor of \eqref{eq:heightstrata}, the action of $e_G$ is
that of $e_{G/H}$. In fact the map
\[
 A(G)_{\Q}\longrightarrow A(G/H)_{\Q},\qquad [S]\longmapsto[S^H],
\]
sends $e_G$ to $e_{G/H}$, as its marks at $K/H$ are the original marks
at $K\geq H$. Put $s=m-\rk(H)$. Then
\[
 \rk(G/H)=r-\rk(H)\geq s+2.
\]
Proposition~\ref{prop:local} makes the permutation class of $e_{G/H}$
zero in $K_0\Fun(B(G/H),\Dcat_s)_{\Q}$ when $s\geq1$.
The assertion at larger ranks follows by inflating the critical-rank
unit formula and using \eqref{eq:obstruction}. For $s=0$, it is ordinary
rational cyclic induction \cite[Theorem 7.6]{CMNN}.

Pointwise dualizable local representations act on compact local
representations: tensoring preserves compactness because its right
adjoint is tensoring with the dual and preserves colimits. Thus the
vanishing local Swan class annihilates the $K_0$ of the $H$-factor.
The preceding filtration argument shows that $e_G$ annihilates
$K_0(\mathcal J_m(G))_{\Q}$.

Set $\varepsilon=\rho_{m,G}(e_G)$. Its image at height $m-1$ is zero
by induction, so \eqref{eq:heightKzero} gives
$\varepsilon=i_*(z)$ for some $z\in K_0(\mathcal J_m(G))_{\Q}$.
The maps preserve the permutation action, and consequently
\begin{equation}\label{eq:compactzero}
 \varepsilon=\varepsilon^2=i_*(e_Gz)=0.
\end{equation}
This completes the induction.
\end{proof}

Thus both the height and the residual group rank decrease by
$\rk(H)$ on an isotropy factor. At the critical rank $r=m+2$, every
factor is again in the critical range for the local Swan relation.

\subsection{Ordinary perfect coefficients}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $n\geq0$ and $G=V_{n+2}$. The exact functor
$X\mapsto\Rpl n\otimes uX$ on $\mathcal S(G)$ annihilates
$\mathcal I_{n+1}(G)$ and takes values in
$\Fun(BG,\Perf(\Rpl n))$. It therefore factors through
$\mathcal Q_n(G)$. Proposition~\ref{prop:quotientvanishing} gives
$\lambda_{\Perf(\Rpl n)}(e_G)=0$.

To obtain the global relation, choose $G\twoheadrightarrow V_2$ and let
$B_G=\Inf_{V_2}^G Z_{p,1}$, using Lemma~\ref{lem:decomposition}.
Its underlying spectrum is integral finite and $p$-primary, and its
full Euler mark is $-p$. The exact functor
\[
 X\longmapsto R_n\otimes uB_G\otimes uX
\]
takes $\mathcal S(G)$ to $\Fun(BG,\Perf(R_n))$.
Indeed, any finite $p$-local spectrum is a retract of the $p$-localization
of a finite integral spectrum \cite[Theorem 2.1]{Neeman}; smashing with the finite $p$-primary
$uB_G$ makes that retract integral finite. The functor annihilates
$\mathcal I_{n+1}(G)$, since its values there are $p$-primary and of
type at least $n+1$ before extension to $R_n$. It too factors through
$\mathcal Q_n(G)$.
On permutation classes its induced map is multiplication by
$[R_n\otimes uB_G]$. Writing $a=\chi^G(B_G)$, cellular additivity and
$e_Ga=-pe_G$ give
\begin{equation}\label{eq:globaldescent}
 0=\lambda_{\Perf(R_n)}(e_G)[R_n\otimes uB_G]
   =\lambda_{\Perf(R_n)}(e_Ga)
   =-p\lambda_{\Perf(R_n)}(e_G).
\end{equation}
Cancel $-p$ rationally and use \eqref{eq:obstruction}.
Any finite abelian group whose $p$-part requires at least $n+2$
generators surjects onto $V_{n+2}$. Inflation of the unit formula
gives proper-subgroup induction for it. Repeated substitution
strictly decreases subgroup order and gives $\mathcal F_n^p(A)$.
The projection formula and transitivity justify substitution for
arbitrary classes \cite[Remark 7.1]{CMNN}.

After extension to $\Rpl n$, prime-to-$p$ group orders are units.
Cyclic induction for the prime-to-$p$ factor
\cite[Theorem 7.6]{CMNN}, combined with the same substitution,
gives $\mathcal F_n(A)$. Extension of scalars preserves these
identities.

For sharpness when $n\geq1$, extend coefficients to $E_n$.
Full homotopy fixed points in $\Perf(E_n)$ are exact by
Lemma~\ref{lem:norm}. Compose them with generic even-minus-odd
rank: for $k=\operatorname{Frac}(\pi_0E_n)$ this is
\[
 \dim_k(\pi_0M\otimes k)-\dim_k(\pi_1M\otimes k).
\]
It is additive by the periodic long exact sequence.
Equations~\eqref{eq:integration} and~\eqref{eq:Erank} send
$\beta_r$ to
\[
 \prod_{j=0}^{r-1}(p^{n+1}-p^j),
\]
which is nonzero for $r\leq n+1$. Thus proper-subgroup induction
fails for $V_{n+1}$. For $n=0$, extend to $H\Q$: the trivial
representation of $C_p$ is not a rational multiple of the regular
representation.
\end{proof}

In particular, for $r=n+2$ the rational Swan ring of $R_n$ satisfies
\begin{equation}\label{eq:unitformula}
 p^r[R_n]=\sum_{c=1}^r(-1)^{c+1}p^{r-c+\binom c2}
 \sum_{\substack{U\leq V_r\\\operatorname{codim}U=c}}
 [R_n[V_r/U]].
\end{equation}
Its displayed coefficients are integral, but the equality is asserted
rationally. Multiplication and the projection formula give the
corresponding identity for every Swan class.

\subsection{Finite Euler witnesses}
The quotient vanishing also gives finite geometric witnesses. Their
existence is a consequence of the argument, not an input to the
ordinary-perfect induction theorem.
\begin{lemma}\label{lem:eulerrank}
If $X$ is finite $V_r$-cell and $\type(uX)\geq d\geq1$, then
$\chi(\Phi^H X)=0$ whenever $\rk(H)\leq d$.
\end{lemma}
\begin{proof}
For $H\ne1$, choose a hyperplane $J<H$. Chromatic Smith theory,
applied to $\Res_J^{V_r}X$ \cite[Theorem 2.1]{BHNNNS}, gives
$\type(\Phi^J X)\geq d-\rk(J)\geq1$.
The cyclic Lefschetz formula identifies $\chi(\Phi^H X)$ with the
alternating trace of a generator of $H/J$ on this zero rational
homology. The formula holds on orbit cells by counting fixed points
and extends through finite cofibers. For $H=1$, use rational
acyclicity directly.
\end{proof}

\begin{proposition}\label{prop:finiteEuler}
For every $m\geq1$ there is an integral finite genuine
$V_{m+1}$-cell spectrum $X_m^{\mathrm{int}}$ with $p$-primary
underlying spectrum of type $m$ and
\[
 \chi^{V_{m+1}}(X_m^{\mathrm{int}})=c_m^{\mathrm{int}}e_{m+1},
 \qquad c_m^{\mathrm{int}}\ne0.
\]
In particular, $R_{m-1}\otimes uX_m^{\mathrm{int}}=0$.
\end{proposition}
\begin{proof}
Put $G=V_{m+1}$, and choose a finite $G$-cell spectrum $W$ with
$\chi^G(W)=p^{m+1}e_G$, using \eqref{eq:burnside}; negative coefficients
are realized by suspensions. Proposition~\ref{prop:quotientvanishing}
gives $[\mathcal L_{m-1,G}W]=0$ rationally. Exactness for compact
localization and cofinality
\cite[Theorem 2.1 and Lemma 0.6]{Neeman} give a compact
$X\in\mathcal I_m(G)$ with $[X]=N[W]$ in $K_0(\mathcal S(G))$ for
some $N>0$. A difference of classes in the kernel is represented by
a sum with a suspension. The full subcategory of finite $p$-local
$G$-cell spectra is triangulated and dense in $\mathcal S(G)$.
Since $[X]=N[W]$ and $W$ belongs to this subcategory, the
dense-subcategory criterion \cite[Corollary 0.10]{Neeman} implies
that $X$ also has a finite cell model.
The additive functions $\chi\Phi^H$ yield
$\chi^G(X)=Np^{m+1}e_G$. Lemma~\ref{lem:eulerrank} then forces
$\type(uX)=m$.

Clear the finitely many prime-to-$p$ denominators in its cell
attachments to obtain an integral finite cell spectrum $X'$ with
$X'_{(p)}\simeq X$. Multiplying the source of an attachment by its
denominator does not change its $p$-local cofiber. Choose a quotient
$G\twoheadrightarrow V_2$, and set
\[
 X_m^{\mathrm{int}}=X'\wedge\Inf_{V_2}^{G}Z_{p,1}.
\]
The extra factor from Lemma~\ref{lem:decomposition} is $p$-primary
underneath, of type one, with full Euler mark $-p$. It makes the
underlying spectrum $p$-primary without changing its type at $p$,
and multiplies its full Euler mark by $-p$. Thus the result is
annihilated by the global $R_{m-1}$ and has the asserted Euler class.
\end{proof}

Thus finite Euler realization follows from vanishing in the chromatic
quotient. The construction determines the Euler class but not the
attaching maps, as in Question~\ref{q:explicit}.

\section{Morava \texorpdfstring{$E$}{E}-theory and chromatic vanishing}\label{sec:applications}
We give the deductions stated in the introduction.
First, $E_n$ receives $R_n$, and $p$ is its only noninvertible prime.
Theorem~\ref{thm:main} therefore gives $\mathcal F_n(A)$-induction
for every finite abelian $A$. A complex orientation $MU\to E_n$
refines to an $E_2$-map by \cite[Theorem 1.2]{ChM}, since $E_n$
is even and $E_\infty$. Its underlying $E_1$-map permits CMNN's
abelian-subgroup induction theorem \cite[Theorem 7.4]{CMNN}.
Substitution of the abelian formulas proves Conjecture~7.22 for
arbitrary finite ambient groups. Remark~\ref{rem:Eshortcut} also
gives the shorter proof specific to $E_n$.

For \eqref{eq:vanishing}, CMNN's criterion
\cite[Theorem 6.7]{CMNN} says that proper-subgroup Swan induction
for $V_r$ over an $E_\infty$-ring $R$ implies
$L_{T(i)}K(R)=0$ for $i\geq r$.
Apply it to $R_n$ with $r=n+2$; this includes $n=0$.
The criterion uses \cite[Proposition 6.6]{CMNN}, whose proof passes
to a Morava-$E$ algebra at the height being tested and invokes
\cite[Theorem 2.1]{MNNMay}. Thus this deduction retains May nilpotence,
though not $K$-theoretic purity.
For an $R_n$-linear category $\mathcal M$, lax symmetric monoidality
of algebraic $K$-theory \cite[Theorem 1.13]{BGTmult} makes
$K(\mathcal M)$ a unital $K(R_n)$-module. After localization it is
a module over the zero ring, and is therefore zero.
This proves \eqref{eq:vanishing}, including the cases $\Perf(R_n)$
and $\Perf(E_n)$.

\section{Explicit models at the prime two}\label{sec:examples}
The models below are independent of Euler-class lifting. The first
is a finite space at height zero; the second is a specified finite
geometric spectrum at positive height.

\subsection{The projective plane}
Let $G=C_2^2$ act on $A=\mathbb{RP}^2$ by
\[
 a[x:y:z]=[-x:y:z],\qquad b[x:y:z]=[x:-y:z],
\]
with basepoint $[0:0:1]$. The full fixed set consists of the three
coordinate points, so $\widetilde\chi(A^G)=2$. Each subgroup of order two fixes
a projective line and an isolated point. All proper reduced Euler
marks consequently vanish, including the trivial mark.
The usual cell attachment gives
\[
 \Sigma^\infty A\simeq\Sigma\Sph/2
\]
underneath. The smooth action has a finite equivariant triangulation
\cite{Illman}, and its Euler class is
\begin{equation}\label{eq:RP2}
 \chi^G(\Sigma_G^\infty A)
 =2[G/G]-\sum_{|H|=2}[G/H]+[G/1]=2e_G.
\end{equation}
Since $\Sph[1/2]$ annihilates the underlying spectrum,
\eqref{eq:RP2} realizes the height-zero induction relation.

\subsection{A positive-height model from four letters}
Let $\Delta=\langle(12)(34),(13)(24)\rangle\leq\Sigma_4$, and let
\[
 \rho=\{(x_1,x_2,x_3,x_4)\in\mathbb R^4:\textstyle\sum x_i=0\}
\]
be the reduced real permutation representation. Its complexification
embeds $\Sigma_4$ in $U(3)$. The proper partition poset
$\mathcal P_4$ has an order complex with thirteen vertices and eighteen
edges. Set
\[
 Y=D\Sigma^\infty\mathcal P_4^\diamond\wedge S^\rho,
\]
where $D$ is genuine Spanier--Whitehead duality and the diamond is
unreduced suspension based at a suspension vertex.
Identify $U(3)$ with $U(\rho\otimes_{\mathbb R}\mathbb C)$ and let
$\kappa$ be conjugation with respect to the real form $\rho$. It fixes
the permutation matrices pointwise. Put
\[
 \mathcal U=U(3)\rtimes\langle\kappa\rangle,\qquad
 J=\Sigma_4\times\langle\kappa\rangle,\qquad
 G=\Delta\times\langle\kappa\rangle\cong C_2^3.
\]
Inflate $Y$ to $J$ with trivial additional involution and define
\begin{equation}\label{eq:type-two-explicit}
 X=\Sigma\,\Res_G^{\mathcal U}
             \Ind_J^{\mathcal U}\Inf_{\Sigma_4}^{J}Y.
\end{equation}
The sphere $S^\rho$ uses the real representation; the unitary
embedding uses its complexification.

\begin{proposition}\label{prop:twoexample}
The spectrum \eqref{eq:type-two-explicit} has an integral finite
$G$-cell model, two-local underlying type two, and
\[
 \Phi^G X\simeq\bigvee^{16}\Sph.
\]
Its proper Euler marks vanish. If $P$ is the projective-plane spectrum
inflated along $G\to\Delta$, then $X^{\mathrm{int}}=X\wedge P$
has $2$-primary underlying spectrum of type two and
\[
 R_1\otimes uX^{\mathrm{int}}=0,\qquad
 \Phi^G X^{\mathrm{int}}\simeq\bigvee^{32}\Sph.
\]
Here $p=2$, so $R_1=L_1^{2,f}\Sph$.
\end{proposition}
\begin{proof}
Duality and representation spheres preserve finite cell spectra for
finite groups. Each orbit cell induced from $J$ to $\mathcal U$,
after restriction to $G$, is a suspension of a compact homogeneous
space $\mathcal U/H$ with $H\leq J$ finite. Equivariant triangulation
and cellular approximation give a finite $G$-cell model \cite{Illman}.
After forgetting $\kappa$ and localizing at $2$, the construction,
apart from the outer suspension, is $F(2)$ as defined in
\cite[Section 4]{BHNNNS}.
Its underlying two-local type is two by their proof of Theorem~2.2,
which applies \cite[Theorem 0.4]{Arone}. The sphere $S^\rho$ uses the
reduced real standard representation: this is the odd-sphere case of
Arone's theorem, not the sphere of the complexification.

For the full fixed points, write $C=C_{U(3)}(\Delta)$.
The three nontrivial characters of $\Delta$ occur once each, so
$C\cong U(1)^3$ and $C\cap\Sigma_4=\Delta$.
The transporter of $\Delta$ into $\Sigma_4$ is $C\Sigma_4$:
an intertwiner identifies the reduced regular character with a
transported permutation character, and adding back the trivial line
shows that the action is regular. A permutation then conjugates it
to the original action. This is the transporter calculation in
\cite[Section 5]{AL}, recalled in the proof of
\cite[Proposition 4.2]{BHNNNS}.
For a based $J$-space $B$, it gives a homeomorphism
\[
 (C/\Delta)_+\wedge B^\Delta
 \longrightarrow (U(3)_+\wedge_{\Sigma_4}B)^\Delta,
 \qquad(c\Delta,b)\longmapsto[c,b],
\]
which commutes with conjugation on the first factor and the
$\kappa$-action on the second.

This comparison also holds in genuine residual $C_2$-spectra.
Suspend the finite $J$-spectrum by the restriction of a sufficiently
large $\mathcal U$-representation $V$ until it is a suspension spectrum
\cite[Chapter XII]{May}. Such restrictions contain every finite
$J$-representation: by Peter--Weyl and Frobenius reciprocity, each
irreducible $J$-representation occurs in the restriction of some
$\mathcal U$-representation, and finite direct sums give the required
multiplicities. Apply the space-level comparison and desuspend using
the induction projection formula.
Since $c$ centralizes $\Delta$, it preserves $V^\Delta$.
The trivialization $(c,v)\mapsto(c,cv)$ of the fixed representation
bundle is well defined over $C/\Delta$ and is conjugation-equivariant,
since $\kappa(cv)=\overline c\,\kappa(v)$.
Thus, with the actual residual actions retained, the comparison is
\[
 \Phi^\Delta\bigl(\Res_G^{\mathcal U}\Ind_J^{\mathcal U}\Inf Y\bigr)
 \simeq \Sigma^\infty_{C_2}(C/\Delta)_+
       \wedge\Inf_1^{C_2}\Phi^\Delta Y.
\]

The characters of $\Delta$ are real. In a real Fourier basis,
conjugation on the quotient three-torus $C/\Delta$ is inversion,
with eight fixed points. The poset $\mathcal P_4^\Delta$ consists
of the three coset partitions of order-two subgroups, and
$\rho^\Delta=0$. Hence $\Phi^\Delta Y\simeq\bigvee^2S^{-1}$,
with trivial extra involution. Taking the remaining geometric fixed
points and the outer suspension gives sixteen degree-zero spheres.
Lemma~\ref{lem:eulerrank} gives zero proper Euler marks.

The projective-plane factor $P$ is $2$-primary underneath, of type
one, with two full fixed spheres. Tensoring retains type two, kills
the underlying spectrum after inverting $2$, and doubles the full
sphere count. This proves the assertions for $X^{\mathrm{int}}$.
\end{proof}

Cellular additivity for $X^{\mathrm{int}}$ gives the following relation
in $K_0\Fun(BG,\Perf(R_1))$, before rationalization:
\[
 32[R_1]-16\!\sum_{\dim H=2}[R_1[G/H]]
          +16\!\sum_{\dim L=1}[R_1[G/L]]-32[R_1[G]]=0.
\]
After division by sixteen, its rational form is
\[
 2[R_1]=\sum_{\dim H=2}[R_1[G/H]]
       -\sum_{\dim L=1}[R_1[G/L]]+2[R_1[G]],
 \qquad G=C_2^3.
\]
Each sum has seven terms.
A sufficiently large even multiple of the real regular representation
suspends the finite cell spectrum to the suspension spectrum of a finite based
$G$-CW complex, without changing any Euler mark
\cite[Chapter XII]{May}. The same observation applies to the integral
witnesses of Proposition~\ref{prop:finiteEuler}. The difference in
Question~\ref{q:explicit} is that \eqref{eq:type-two-explicit} specifies
the geometric operations, whereas general Euler-class lifting does
not determine the attaching maps.

\smallskip
\noindent Numbered citations to versioned arXiv references refer to
the indicated versions.

\end{document}